\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\begin{document}
\title{Non-singular bicomplex matrices of small rank}
\hypersetup{pdftitle={Non-singular bicomplex matrices of small rank},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 1, 28 December 2026}
\maketitle
\begin{abstract}
Amita, Prakash, Wagh, Kumar, and Anjali defined the rank $\rho(A)$ of a bicomplex matrix $A$ through chains of nested non-singular submatrices. They proved that $\rho(A)=n$ for every non-singular $n\times n$ matrix whose entries are all non-singular if $n\le3$, and asked if this is true for all $n$. We show that it is false for every $n\ge4$, and that the rank does not even grow with $n$: for every $n\ge4$ there is such a matrix with $\rho(A)\le3$. The matrix is explicit. The results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $\mathbb C_2$ be the ring of bicomplex numbers. With the idempotents $e_1,e_2$, every $\xi\in\mathbb C_2$ is $\xi={}^1\xi e_1+{}^2\xi e_2$ with unique ${}^1\xi,{}^2\xi\in\mathbb C$, and $\xi\mapsto({}^1\xi,{}^2\xi)$ is a ring isomorphism from $\mathbb C_2$ to $\mathbb C\times\mathbb C$. The set $O_2$ of \emph{singular} numbers consists of the $\xi$ with ${}^1\xi=0$ or ${}^2\xi=0$. A square matrix $A={}^1A\,e_1+{}^2A\,e_2$ is \emph{non-singular} if $\det A\notin O_2$, that is, if the complex matrices ${}^1A$ and ${}^2A$ are both invertible.

For matrices $B$ and $A$ write $B\preccurlyeq A$ if $B$ is a submatrix of $A$, where the rows and columns need not be adjacent. The authors of \cite{am} define the \emph{rank} $\rho(A)$ as the largest $r$ for which there are non-singular matrices
\[B_1\preccurlyeq B_2\preccurlyeq\dots\preccurlyeq B_r\preccurlyeq A,\qquad B_k\text{ of order }k,\]
and $\rho(A)=0$ if there is no such $r\geq1$. For complex matrices this is the usual rank. For bicomplex matrices it can be smaller than expected, because a submatrix can be singular in one of the two components only. If $A$ is non-singular of order $n\le3$ and no entry of $A$ lies in $O_2$, then $\rho(A)=n$ \cite[Section~2]{am}. The authors ask the following question.

\medskip\noindent\textbf{Problem 1} \cite{am}. \emph{Let $A$ be a non-singular $n\times n$ matrix over $\mathbb C_2$ such that no entry lies in $O_2$. Is $\rho(A)=n$ for all $n$?}
\medskip

\begin{theorem}\label{thm:main}
For every $n\ge4$ there is a non-singular $n\times n$ matrix $A$ over $\mathbb C_2$ without entries in $O_2$ such that $\rho(A)\le3$. For $n=4$ there is such a matrix with $\rho(A)\le2$.
\end{theorem}

So the answer to Problem~1 is yes if and only if $n\le3$. For the matrices that we construct, a computer calculation gives $\rho(A)=3$ for $5\le n\le9$ and $\rho(A)=2$ for $n=4$. We do not know if the bound $3$ can be lowered to $2$ for large $n$.

The second version of \cite{am}, of December 2026, still poses the problem. The Lean formalization of \cite{am} by Google DeepMind \cite{fp} contains a proof of the case $n\le3$, and its description lists Problem~1 as an open question. We found no earlier answer.

\section{The matrix}
Let $n\ge4$. The rows and columns are indexed by $\mathbb Z_n=\{0,1,\dots,n-1\}$. For $x,y\in\mathbb Z_n$ let $\delta(x,y)\in\{0,\dots,n-1\}$ be the residue of $y-x$ modulo $n$, that is, the number of steps from $x$ to $y$ in the positive direction. Let $S$ be the matrix with $S_{ij}=1$ if $j=i+1$ in $\mathbb Z_n$ and $S_{ij}=0$ otherwise. Put $X=I+2S$, $c_0=(1-(-2)^n)^{-1}$, and
\[P_{ij}=c_0(-2)^{\delta(i,j)}.\]
Then $(XP)_{ij}=P_{ij}+2P_{i+1,j}$. For $j=i$ this is $c_0(1+2(-2)^{n-1})=1$, and for $j\ne i$ we have $\delta(i+1,j)=\delta(i,j)-1$, so it is $0$. Hence $P=X^{-1}$. All entries of $P$ are nonzero.

Let $s=\lfloor n/2\rfloor$ and
\[A=X^{-1}e_1+(XS^s)^{-1}e_2 .\]
Both components are invertible, so $A$ is non-singular. The second component is $S^{-s}P$, with entries
\begin{equation}\label{eq:shift}
(S^{-s}P)_{ij}=P_{i-s,j}=P_{i,j+s}\ne0.
\end{equation}
So no entry of $A$ lies in $O_2$.

\section{The rank is at most three}
For $x\ne y$ in $\mathbb Z_n$ let $[x,y)=\{x,x+1,\dots,y-1\}$ be the cyclic interval. Then $\mathbb Z_n$ is the disjoint union of $[x,y)$ and $[y,x)$.

\begin{lemma}\label{lem:sep}
Let $I,J\subseteq\mathbb Z_n$ with $|I|=|J|$, and suppose that the submatrix $P[I,J]$ is non-singular. Then $J\cap[x,y)\ne\emptyset$ for all $x\neq y$ in $I$.
\end{lemma}
\begin{proof}
Let $j\in\mathbb Z_n\setminus[x,y)$. On the way from $x$ to $j$ in the positive direction we meet $y$, so $\delta(x,j)=\delta(x,y)+\delta(y,j)$ and $P_{xj}=(-2)^{\delta(x,y)}P_{yj}$. If this holds for all $j\in J$, then two rows of $P[I,J]$ are proportional.
\end{proof}

\begin{lemma}\label{lem:cross}
Let $x\neq y$ and $c,e$ be elements of $\mathbb Z_n$. It is impossible that $c,c+s\in[x,y)$ and $e,e+s\in[y,x)$.
\end{lemma}
\begin{proof}
Removing $c$ and $c+s$ from the cycle leaves two cyclic intervals with $s-1$ and $n-s-1$ elements. Both numbers are at most $s$. The interval $[y,x)$ contains neither $c$ nor $c+s$, so it has at most $s$ elements. But $\delta(e,e+s)=s$ and $\delta(e+s,e)=n-s\ge s$, so a cyclic interval that contains $e$ and $e+s$ has at least $s+1$ elements.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that $\rho(A)\ge4$. Then there are non-singular submatrices $A[I_3,J_3]$ and $A[I_4,J_4]$ of orders $3$ and $4$ with $I_4=I_3\cup\{r\}$ and $J_4=J_3\cup\{c\}$. Let $b$ be the first element of $I_3$ that we meet from $r$ in the positive direction, $a$ the last one, and $t$ the third one, so that the cyclic order is $r,b,t,a$. Put $U=[a,b)$ and $V=[b,a)$. Then
\[U=[a,r)\cup[r,b),\qquad V=[b,t)\cup[t,a).\]
By Lemma~\ref{lem:sep} for the first component, $J_4$ meets each of these four disjoint intervals, so it has exactly one element in each of them. Also $J_3$ meets $[b,t)$ and $[t,a)$. So the two elements of $J_4$ in $V$ belong to $J_3$, and hence $c\in U$.

By \eqref{eq:shift}, the second component of $A[I,J]$ is $P[I,J+s]$ up to the order of the columns. The same argument shows that $c+s\in U$ and that exactly two elements $e\in J_3$ satisfy $e+s\in V$. Since $|J_3|=3$, there is an element $e\in J_3$ with $e\in V$ and $e+s\in V$. This contradicts Lemma~\ref{lem:cross}.

Now let $n=4$, so $s=2$. We show that $A$ has no non-singular submatrix of order $3$. By the formula for the adjugate, the submatrix of an invertible matrix $M$ without row $i$ and column $j$ is non-singular if and only if $(M^{-1})_{ji}\ne0$. The inverses of the two components are $X=I+2S$ and $XS^2=S^2+2S^3$. No position is nonzero in both, so every submatrix of order $3$ of $A$ is singular.
\end{proof}

The argument for $n=4$ also works for $n\geq5$ with $S^2$ in place of $S^s$. It gives a matrix without non-singular submatrices of order $n-1$, and so a second, simpler proof that the answer to Problem~1 is negative for all $n\ge4$, with the weaker bound $\rho(A)\le n-2$.

\section{Formalization}
\begin{sloppypar}
Theorem~\ref{thm:main} is formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. Our files are \path{Proofs/BicoRank.lean} and \path{Proofs/BicoRankThree.lean} in the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{0bdafba527373d8a22bae84b9449d714e2db13b6}). The file \path{Proofs/Check/BicoRankThree.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The main definitions and statements are as follows, with some symbols written in ASCII. They are in the namespace \texttt{BicoRank}.
\end{sloppypar}
{\small
\begin{verbatim}
abbrev C2 := Complex x Complex

def HasChain (A : Matrix (Fin n) (Fin n) C2) (r : Nat) : Prop :=
  exists f g : forall k : Fin r, OrderEmbedding (Fin (k + 1)) (Fin n),
    (forall k, IsUnit (A.submatrix (f k) (g k)).det) /\
    forall k l, k <= l -> Set.range (f k) <= Set.range (f l) /\
      Set.range (g k) <= Set.range (g l)

noncomputable def rho (A : Matrix (Fin n) (Fin n) C2) : Nat :=
  Nat.findGreatest (HasChain A) n

theorem exists_rho_le (n : Nat) (hn : 4 <= n) :
    exists A : Matrix (Fin n) (Fin n) C2,
      IsUnit A.det /\ (forall i j, IsUnit (A i j)) /\ rho A <= n - 2

theorem exists_rho_le_three (n : Nat) (hn : 4 <= n) :
    exists A : Matrix (Fin n) (Fin n) C2,
      IsUnit A.det /\ (forall i j, IsUnit (A i j)) /\ rho A <= 3
\end{verbatim}
}
\begin{sloppypar}
Here \texttt{C2} is $\mathbb C\times\mathbb C$, which represents $\mathbb C_2$ through the idempotent components, and \texttt{IsUnit} means that both components are nonzero, that is, that the number is not in $O_2$. The maps \texttt{f k} and \texttt{g k} are the increasing enumerations of the rows and columns of $B_{k+1}$. The case $n=4$ of Theorem~\ref{thm:main} is \texttt{exists\_rho\_le} for $n=4$. The values of $\rho(A)$ for $n\le9$ in the introduction are not part of the formalization.
\end{sloppypar}

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}